\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\V}{\mathcal V}
\newcommand{\U}{\mathcal U}

\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\lcm}{lcm}
\allowdisplaybreaks[1]
\date{}
\dedicatory{\upshape This is the twenty-third paper in the series \emph{Complex Geometry of Integers}.}
\title[Coefficient tests for twisted divisor sums]{Periodicity of the shortest coefficient test for twisted divisor sums}
\hypersetup{pdftitle={Periodicity of the shortest coefficient test for twisted divisor sums},pdfauthor={Rui Hao}}
\author{Rui Hao}

\begin{document}
\begin{abstract}
We study the first nonzero coefficient of a linear combination of
dilated divisor sums twisted by roots of unity. At level $M$ a dilation
$d$ and a twist of order $c$ are allowed when $dc^2$ divides $M$.
Fix any finite nonempty set of pairs of nonnegative integer weights
and Euler derivative orders. We prove that the largest possible first
index, divided by $M$, depends only on $\gcd(M,L)$ for a fixed integer
$L$. The proof separates the weights and orders on every unit class
modulo the square root of the largest square dividing a sufficiently
large integer. We give a basis and compute the exact bound on an
infinite family of levels where the normalized value alternates between
$16$ and $33/2$. For even weights we also identify the rank of each
coefficient prefix with a rank of residues of Borel transforms.
\end{abstract}
\maketitle

\section{First nonzero coefficients}

\noindent\textbf{Two series that first differ at term 33.}
How many coefficients determine a series in a space of dimension~$32$?
Consider the two $4\times4$ arrays
\[
  \left(D^j\bigl(S_w(q^d)\bigr)\right)_
  {\substack{w=0,2,4,6\\ j=0,1,2,3}},
 \qquad d=1,2,\qquad
 S_w(q)=\sum_{n\ge1}\left(\sum_{a\mid n}a^w\right)q^n,
 \quad D=q\,\frac{\dd}{\dd q}.
\]
Rows fix $w$ and columns fix $j$. Apply $D$ after substituting $q^d$.
The second array has only even powers. Linear combinations $A$ and $B$
from the respective arrays can agree through $q^{32}$ and satisfy
\[
 \begin{array}{c|rrr}
 n & 31 & 32 & 33\\\hline
 {[q^n]A} & 0 & 311\,566\,500 & -20\,643\,840\\
 {[q^n]B} & 0 & 311\,566\,500 & 0
 \end{array}\,.
\]
The coefficient of $q^{31}$ adds no independent condition. The next
two coefficients raise the rank from $30$ to $31$ and then to $32$.
Thus the first $33$ coefficients determine every series in the span,
and no shorter prefix suffices. Section~\ref{sec:examples} gives the
construction and proof.

\subsection*{The general coefficient test}
Write $\ee(x)=\exp(2\pi\ii x)$, $\sigma_w(n)=\sum_{a\mid n}a^w$ and
$D=q\,\dd/\dd q$. For a positive integer $d$ and a rational class
$\alpha\in\Q/\Z$ consider the series
\[
 F_{w,d,\alpha}(q)=\sum_{n\ge1}\sigma_w(n)\ee(\alpha n)q^{dn}.
\]
These series converge in the open unit disk. Their coefficients will
also be used formally. The order $c$ of $\alpha$ is its reduced
denominator, with $c=1$ for $\alpha=0$. We place $(d,\alpha)$ at
level $M$ whenever $dc^2\mid M$. Thus any finite collection of such
pairs occurs at a common level.

Fix a nonempty finite set $I\subset\Z_{\ge0}^2$ and put $t=|I|$.
At each positive integer $M$ define
\[
 \V_I(M)=\operatorname{span}_{\C}
 \{D^j F_{w,d,\alpha}:(w,j)\in I,\ d\,\operatorname{ord}(\alpha)^2\mid M\}.
\]
Let $\pi_N f=([q^n]f)_{1\le n\le N}$, including the empty prefix for
$N=0$. We seek the shortest prefix which determines $f\in\V_I(M)$,
or equivalently the largest order of vanishing at $0$,
\begin{equation}\label{eq:defB}
 B_I(M)=\min\{N:\pi_N|_{\V_I(M)}\text{ is injective}\}
       =\max_{0\ne f\in\V_I(M)}\min\{n:[q^n]f\ne0\}.
\end{equation}
The kernels decrease to zero in a finite dimensional space, so both
extrema exist. We use constant complex coefficients throughout. Arbitrary
products would allow orders of vanishing to grow even at a fixed level.

\begin{theorem}\label{th:main}
There is a positive integer $L=L(I)$ such that for every $M\ge1$,
with $T=\gcd(M,L)$,
\begin{equation}\label{eq:period}
 B_I(M)=\frac{M}{T}B_I(T).
\end{equation}
In particular $B_I(M)/M$ is periodic with finite rational range and
$tM\le B_I(M)\ll_I M$.
\end{theorem}

We prove a stronger assertion about all kernels beyond any fixed
positive fraction of the level. Put $S_s f(q)=f(q^s)$ and
$\mathcal K_I(M,N)=\{f\in\V_I(M):\pi_N f=0\}$.

\begin{theorem}\label{th:kernel}
For each $0<\eps\le1$ there is an integer $L=L(I,\eps)$ such that,
for $T=\gcd(M,L)$ and $s=M/T$,
\begin{equation}\label{eq:kernel}
 \mathcal K_I(M,N)=S_s\mathcal K_I(T,\lfloor N/s\rfloor)
 \qquad(N\ge\eps M).
\end{equation}
\end{theorem}

The factor $t$ in the lower bound is attained for many choices of
$I$ and $M$. An obstruction already occurs among the first $32$
coefficients at level $2$. For $J\ge0$ write
\[
 I_J=\{0,2,4,6\}\times\{0,\ldots,J\}.
\]
The space $\V_{I_3}(2)$ has dimension $32$. Its first $32$ rows have
rank $31$, and row $33$ completes the rank.

\begin{theorem}\label{th:family}
Suppose $M=M_0Q$, where $M_0\mid75600$ and $Q$ is squarefree with
all prime factors greater than $1661$. The value $Q=1$ is allowed.
Then
\[
 B_{I_2}(M)=12M,\qquad
 B_{I_3}(M)=
 \begin{cases}
 16M&\text{if $M$ is odd},\\
 33M/2&\text{if $M$ is even}.
 \end{cases}
\]
\end{theorem}

Theorem~\ref{th:family} uses a finite computation with integer
matrices, given in Section~\ref{sec:examples}. The general period law
has an analytic proof independent of this computation.

\subsection{Related questions}
For a fixed dilation $d$, varying the phases at level $M$ amounts
to allowing an arbitrary periodic factor in $n$ whose period divides
the largest $c$ with $dc^2\mid M$. Hao~\cite{sampling} determines
optimal residue samples for dilated higher divisor functions with a
common prescribed period and treats the effects of removing trivial
factorizations. Here the permitted period varies with $d$, and
several sequences $n^j\sigma_w(n)$ occur in the same test. Their
separation on a single residue class is the main issue in the period
law. The sharp tests in \cite{hilbert} concern Dirichlet coefficients
of bounded-degree polynomials in derivatives of Hilbert's series and
related series. In \eqref{eq:defB} the coefficient index is the
exponent of $q$, and the varying parameter is the level.

Dorigoni and Kleinschmidt~\cite{DK} study the expansion of Lambert
series at roots of unity. In Section~\ref{sec:residues} we use the
arithmetic of the twist under a finite Fourier transform to transfer
our coefficient tests to positive poles. The coefficient results
themselves use only elementary arithmetic and linear algebra.

\section{Phase elimination and the local rank condition}\label{sec:basis}

For $K\ge1$ put
\[
 c(K)=\prod_{p\mid K}p^{\lfloor v_p(K)/2\rfloor},\qquad
 \U(c)=(\Z/c\Z)^\times .
\]
We use the sole class $0$ for $\U(1)$. For $d\mid M$ put $K=M/d$
and $c_d=c(K)$. The allowed phases at $d$ constitute
$c_d^{-1}\Z/\Z$. They have unique representations
\begin{equation}\label{eq:phases}
 \alpha=\sum_{p^a\parallel c_d}\frac{h_p}{p^a}\pmod 1,
 \qquad 0\le h_p<p^a.
\end{equation}
Retain the phases for which $h_p<\varphi(p^a)$ for every $p$,
where $\varphi$ is Euler's totient function. For $c_d=1$ retain $0$.

\begin{lemma}\label{lem:elim}
The retained columns span $\V_I(M)$. For each $d$, the matrix
with entries $\ee(\alpha u)$, indexed by unit classes $u\in\U(c_d)$
and retained phases $\alpha$, is square and invertible.
\end{lemma}
\begin{proof}
For $p\mid c_d$ one has
\begin{equation}\label{eq:relation}
 \sum_{b=0}^{p-1}F_{w,d,\alpha+b/p}
 =p(1+p^w)F_{w,pd,p\alpha}-p^{w+1}F_{w,p^2d,p^2\alpha}.
\end{equation}
Indeed the left side restricts $n$ to multiples of $p$, and
\[
 \sigma_w(pu)=(1+p^w)\sigma_w(u)-p^w\ind_{p\mid u}\sigma_w(u/p)
\]
with the last term interpreted as zero for $p\nmid u$. Both terms
on the right of \eqref{eq:relation} are allowed since $p^2\mid K$
and multiplication of the phase by $p$ reduces the permitted
$p$-part of its denominator by a factor of $p$. Apply $D^j$ to
preserve the relation at order $j$.

For a phase with $h_p\ge\varphi(p^a)$ the left side of
\eqref{eq:relation} runs through all $p$ lifts of $h_p\bmod p^{a-1}$.
Exactly one lies outside the retained range at $p$. Solving for it
reduces the number of offending components at the same $d$, or
increases $d$. Both procedures terminate since $d\mid M$.
Finally, by the Chinese remainder theorem the stated matrix is a
tensor product of Vandermonde matrices on the primitive $p^a$-th roots
of unity with exponents $0,\ldots,\varphi(p^a)-1$.
\end{proof}

For a positive integer $n$ write
\[
 v_I(n)=(n^j\sigma_w(n))_{(w,j)\in I}.
\]
The local rows at $K$ and $u\in\U(c(K))$ are those with
\begin{equation}\label{eq:rows}
 (n,K)=1,\qquad n\equiv u\pmod {c(K)}.
\end{equation}
Here and below $(n,K)$ denotes the greatest common divisor.

\begin{lemma}\label{lem:tri}
Suppose a combination of retained columns vanishes through $q^N$,
and the coefficients of all columns of smaller dilation than $d$
are zero. If, for every $u\in\U(c(K))$, the rows $v_I(n)$ satisfying
\eqref{eq:rows} with $dn\le N$ have rank $t$, then all coefficients
at dilation $d$ are zero. The same statement holds without a cutoff.
\end{lemma}
\begin{proof}
For these $n$ we have $(dn,M)=d$. Every contributing dilation
divides $d$. If $A_{w,j,\alpha}$ denotes the coefficient of the
corresponding column at $d$, the row at $dn$ reads
\[
 0=\sum_{(w,j)\in I}n^j\sigma_w(n)d^j
            \sum_{\alpha\ {\rm retained}}A_{w,j,\alpha}\ee(\alpha u).
\]
The rank condition makes each inner sum zero. Lemma~\ref{lem:elim}
then recovers every $A_{w,j,\alpha}$.
\end{proof}

\section{Uniform rank inside a fixed interval}\label{sec:local}

\begin{proposition}\label{prop:local}
Let $0<\eta<\theta<1$. For all sufficiently large $K$, uniformly in
$u\in\U(c(K))$, the rows $v_I(n)$ satisfying \eqref{eq:rows} with
$\eta K<n<\theta K$ span $\C^t$.
\end{proposition}

The rows will be chosen near finitely many fixed fractions of $K$.
For a positive weight we prescribe one prime factor of $n$ to
distinguish pairs having the same sum $w+j$. To separate the columns
of weight zero we use additional integers with many prescribed prime
factors.

Put $H=\log K$, $W=\max_{(w,j)\in I} w$, and
\[
 b=4t(W+1)+10,\qquad \delta=H^{-b},\qquad Y=H^{b+2}.
\]
Call a prime available if $H^2\le p\le H^4$ and $p\nmid K$.
There are more than any fixed multiple of $\log H$ available primes
for large $K$. Indeed $K$ has $O(H)$ distinct prime factors, and
the elementary lower bound $\pi(X)\gg X/\log X$ for the number of
primes up to $X$ follows from
\[
 \frac{4^m}{2m+1}\le \binom{2m}{m}\le(2m)^{\pi(2m)}.
\]
For the upper bound each prime power $p^a\le2m$ contributes at most
one unit to the exponent of $p$ in the binomial coefficient.

\begin{lemma}\label{lem:sieve}
Fix $A_0>0$. Let $P$ be a product of at most $A_0\log H$ distinct
available primes and put $c=c(K)$. For $x\in(\eta,\theta)$ with
$x+\delta<\theta$, there are
\begin{equation}\label{eq:count}
 \gg\frac{\delta K}{PcH}
\end{equation}
positive integers $r$ such that
\[
 x<Pr/K\le x+\delta,\qquad
 r\equiv uP^{-1}\pmod c,\qquad (r,K)=1,
\]
and every prime factor of $r$ exceeds $Y$. The implied constant is
uniform in $u,P,x$.
\end{lemma}
\begin{proof}
Primes dividing $c$ are excluded by the congruence. Let $\mathcal P$
be the primes $p\nmid c$ with $p\le Y$ or $p\mid K$. Their reciprocal
sum satisfies
\[
 A=\sum_{p\in\mathcal P}\frac1p
 \le \exp(1)\log\zeta(1+1/\log Y)+O(H/Y)
 =O(\log\log Y).
\]
In fact $p^{1/\log Y}\le\exp(1)$ for $p\le Y$, and the Euler
product bounds the resulting sum. The integral test gives
$\zeta(1+1/\log Y)\le 1+\log Y$. Consequently
\[
 \prod_{p\in\mathcal P}(1-1/p)\ge\exp(-2A)\gg(\log Y)^{-C}
\]
for some fixed $C$, which exceeds $H^{-1}$ for large $K$.

For a subset of $\mathcal P$ with product $m$, the Chinese remainder
theorem counts $r$ in the required interval and progression divisible
by $m$ as $\delta K/(Pcm)+O(1)$. Use the lower inclusion-exclusion
bound through an odd order $\ell\sim\log H$. The density from this
truncation differs from the full product by at most
$A^{\ell+1}/(\ell+1)!=o(H^{-2})$, by the adjacent upper bound.
The total rounding error is at most a constant times
\[
 (2+Y+O(H))^{\ell+1}=\exp(O((\log H)^2))=K^{o(1)}.
\]
Since $c\le\sqrt K$ and $P\le H^{4A_0\log H}=K^{o(1)}$, the
right side of \eqref{eq:count} is at least $K^{1/2-o(1)}$, which
absorbs this error.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
Divide each column by $K^{w+j}$. By reversing divisors the entries
become
\begin{equation}\label{eq:scaled}
 (n/K)^{w+j}\sigma_{-w}(n).
\end{equation}
We first construct a square block on the positive weights, and then
a second block on weight zero. If either set is empty we use the
construction for the other set alone.

\smallskip\noindent
\emph{Positive weights.}
Take a fixed set of more than $\max_{(w,j)\in I}(w+j)$ distinct
rational points $x\in(\eta,\theta)$ and choose $W+1$ distinct
available primes $p$. On their Cartesian product form the matrix
with columns
\[
 x^{w+j}(1+p^{-w})\qquad ((w,j)\in I,\ w>0).
\]
A vanishing linear combination gives a polynomial in $x$ and $y=1/p$
vanishing on the grid. Interpolation in both variables makes the
polynomial zero. The monomial $x^{w+j}y^w$ identifies its column
uniquely, so all coefficients vanish. Choose an invertible square
minor using all these columns and denote its matrix by $A_*$.
Multiplication of each row by $p^W$ and a fixed common denominator
for the powers of $x$ gives an integer matrix. Thus
\begin{equation}\label{eq:det}
 |\det A_*|\gg H^{-4Wt}.
\end{equation}

For each chosen row use Lemma~\ref{lem:sieve} with $P=p$ and $n=pr$.
Since $r$ has at most $O(H)$ distinct prime factors, all exceeding
$Y$, for $w\ge1$ we have
\[
 1\le\sigma_{-w}(r)
 \le\prod_{\ell\mid r,\ \ell\ {\rm prime}}(1-\ell^{-w})^{-1}
 \le\exp(O(H/Y))=1+O(\delta).
\]
The prime $p$ is smaller than $Y$, so $(p,r)=1$. The resulting
positive-weight block is $A_*+O(\delta)$ entrywise.

We may require $\tau(n)=\sigma_0(n)\le H^{b+5}$ on each such row.
Indeed let $X=K/p$ and $u'=up^{-1}\bmod c$. Pairing divisors on
opposite sides of $\sqrt r$ gives
\[
 \sum_{\substack{r\le X\\r\equiv u'\bmod c}}\tau(r)
 \le 2\sum_{\substack{a\le\sqrt X\\(a,c)=1}}
                \left(\frac{X}{ac}+1\right)
 \le \frac{2X(1+\log X)}{c}+2\sqrt X.
\]
Here $r/a$ is in one class modulo $c$ when $a\mid r$.
Divide by \eqref{eq:count} and use $c/\sqrt X\le\sqrt p\le H^2$.
The average over the admissible $r$ is $O(H^{b+3})$, which suffices
since $\tau(pr)=2\tau(r)$.

\smallskip\noindent
\emph{Weight zero.}
Choose fixed rational points in $(\eta,\theta)$ giving an invertible
square evaluation matrix $E_*=(x^j)_{x,\,(0,j)\in I}$. Such rows
can be selected by ordinary polynomial interpolation. At each point
take $P$ to be a product of
$\lceil(2b+10)\log_2 H\rceil$ distinct available primes and apply
Lemma~\ref{lem:sieve} with $A_0$ large enough. Then $n=Pr$ satisfies
$\tau(n)\ge H^{2b+10}$. Divide these rows of \eqref{eq:scaled} by
$\tau(n)$. The weight-zero block becomes $E=E_*+O(\delta)$ and
has uniformly bounded inverse. The entries on positive weights
are $O(H^{-2b-9})$ because $\sigma_{-w}(n)\le 1+\log n$ for $w\ge1$.

\smallskip\noindent
\emph{Combining the rows.}
With positive weights first, the resulting matrix is
\[
 \begin{pmatrix}
  A_*+O(\delta)& U\\
  V&E
 \end{pmatrix},
 \qquad U=O(H^{b+5}),\quad V=O(H^{-2b-9}).
\]
Eliminating the upper right block changes the upper left block
by $-UE^{-1}V=O(H^{-b-4})$. Its determinant now differs from
$\det A_*$ by $O(H^{-b})$ since the dimension is fixed and $A_*$
has bounded entries. This is smaller than \eqref{eq:det} for large
$K$. All chosen integers satisfy \eqref{eq:rows}, and the lower
bounds were uniform in $u$.
\end{proof}

\section{Dimension and periodicity}\label{sec:period}

\begin{proposition}\label{prop:dim}
The retained columns in Lemma~\ref{lem:elim} form a basis. For each
discarded column, choose one elimination relation \eqref{eq:relation}
at the specified order $j$. These relations form a basis of all
constant linear relations. In particular
\begin{equation}\label{eq:dim}
 \dim\V_I(M)=tR(M),\qquad R(M)=\sum_{K\mid M}\varphi(c(K)).
\end{equation}
The function $R$ is multiplicative, with $R(1)=1$ and
\[
 R(p^{2k})=p^k+p^{k-1},\qquad R(p^{2k-1})=2p^{k-1}\qquad(k\ge1).
\]
\end{proposition}

\begin{proof}
For every fixed $K$, take a sufficiently large prime $\ell\nmid K$.
The local rows of Proposition~\ref{prop:local} for $K\ell$ satisfy
\eqref{eq:rows} for $K$ since $c(K\ell)=c(K)$. This gives full
local rank without a cutoff at every $K$. Apply Lemma~\ref{lem:tri}
in increasing order of $d$ to any relation on the retained columns.
They are independent. The elimination relations are triangular with
unit leading coefficient when the dilations are ordered increasingly
and the number of offending components decreasingly at each dilation.
Their number is the number of discarded columns, proving completeness.
Counting \eqref{eq:phases} gives \eqref{eq:dim}. Multiplicativity
follows from that of $K\mapsto\varphi(c(K))$, and summing
$\varphi(p^{\lfloor a/2\rfloor})$ gives the displayed values.
\end{proof}

\begin{example}
At level $4$ and for each pair $(w,j)$ the only relation up to scale
is obtained by applying $D^j$ to
\[
 F(q)+F(-q)-2(1+2^w)F(q^2)+2^{w+1}F(q^4)=0,
 \qquad F=F_{w,1,0}.
\]
Thus each pair contributes three dimensions.
\end{example}

\begin{lemma}\label{lem:lower}
For $m\mid M$ one has $B_I(M)/M\ge B_I(m)/m\ge t$.
For a singleton $I$ the identity $B_I(M)=M$ holds at every level.
\end{lemma}
\begin{proof}
Write $s=M/m$. Then $D^j S_s=s^j S_s D^j$ and
$S_s\V_I(m)\subset\V_I(M)$. Substitution multiplies the first index
by $s$. The dimension at level $1$ is $t$ by Proposition~\ref{prop:dim},
so $B_I(1)\ge t$. For a singleton, every unit class modulo $c(K)$
lifts to a unit modulo $K$, by the Chinese remainder theorem. Choose
one representative $1\le n\le K$ of the lift. Its row $v_I(n)$
is nonzero. Lemma~\ref{lem:tri} applies with $N=M$ at every dilation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:kernel}]
Use Proposition~\ref{prop:local} with $\eta=\eps/3$ and
$\theta=2\eps/3$. Let $K_*\ge2$ be a threshold valid for every
$K\ge K_*$. Set
\[
 L=\lcm(1,2,\ldots,K_*-1),\qquad T=\gcd(M,L),\qquad s=M/T.
\]
Expand $f\in\mathcal K_I(M,N)$ in the retained basis. In increasing
order of $d$, apply Lemma~\ref{lem:tri} whenever $K=M/d\ge K_*$.
These dilations form an initial segment, and the needed indices
satisfy $dn<\theta M\le N$. All these columns have zero coefficient.

Every remaining $K$ divides $T$. Its dilation is $d=s(T/K)$, and
the allowed phases at $T/K$ at level $T$ are exactly those at $d$
at level $M$. Thus $f=S_s g$ with $g\in\V_I(T)$. Its prefix vanishes
precisely when $\pi_{\lfloor N/s\rfloor}g=0$. The inclusion
$S_s\V_I(T)\subset\V_I(M)$ gives the converse.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Take $\eps=1$ in Theorem~\ref{th:kernel}. By Lemma~\ref{lem:lower},
$B_I(M)\ge sB_I(T)\ge M$. At $N=sB_I(T)$ the right side of
\eqref{eq:kernel} is zero. This proves \eqref{eq:period}.
Since $\gcd(M+L,L)=\gcd(M,L)$, the ratio has period $L$.
\end{proof}

\begin{corollary}
Each attained value $v$ of $B_I(M)/M$ occurs on a set of levels
of positive natural density
\[
 \frac1L\sum_{\substack{T\mid L\\B_I(T)=vT}}\varphi(L/T).
\]
The maximum value is $B_I(L)/L$ and the minimum is $B_I(1)$.
\end{corollary}
\begin{proof}
Exactly $\varphi(L/T)$ classes modulo $L$ have greatest common
divisor $T$ with $L$. The extremal values follow from
Lemma~\ref{lem:lower}.
\end{proof}

The threshold in Proposition~\ref{prop:local} supplies a period.
Determining the least period for a given $I$ is a separate problem.

\section{An exceptional row and an infinite family}\label{sec:examples}

\subsection{The obstruction at level two}
Take $I=I_3$. At $M=2$ the two dilations $1,2$ each give sixteen
columns of phase zero. The odd rows involve only dilation $1$.
Among $1,3,\ldots,31$ there are ten primes. At a prime $p$ the
entries of $v_I(p)$ are values of the polynomials
\[
 X^j(1+X^w),\qquad (w,j)\in I_3,
\]
of degrees at most nine. The row at $1$ is half their evaluation
at $1$. Hence these eleven rows have rank at most ten. The five
remaining odd indices $9,15,21,25,27$ add at most five dimensions,
and the even indices add at most sixteen. Thus $\pi_{32}$ has rank
at most $31$ on $\V_{I_3}(2)$.

For an explicit vector annihilating the odd rows through $31$, arrange
its entries in rows indexed by $w=0,2,4,6$ and columns indexed by
$j=0,1,2,3$. Direct substitution gives
\[
 C=\begin{pmatrix}
 -1575&2519&931&2541\\
 644&-5060&-2555&-21\\
 2555&21&49&-1\\
 -49&1&0&0
 \end{pmatrix},
 \qquad
 \sum_{w,j} C_{w,j} 33^j\sigma_w(33)=-20\,643\,840.
\]
For the opening example put
\[
 A(q)=\sum_{w,j}C_{w,j}D^j\bigl(S_w(q)\bigr),\qquad
 B(q)=\sum_{w,j}E_{w,j}D^j\bigl(S_w(q^2)\bigr),
\]
where $E$ is determined by $[q^{2k}]B=[q^{2k}]A$ for $1\le k\le16$.
The even rows can be cancelled by the dilation $2$ columns. Indeed
their block through $32$ is the matrix with rows $v_I(1),\ldots,v_I(16)$
up to multiplication of the columns by $2^j$.

For clarity, order the pairs $(w,j)$ lexicographically, use increasing
rows and put $P_0=1\,000\,000\,007$. The following determinants of
the unscaled rows $v_I(n)$ are reduced modulo $P_0$.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Row indices & Determinant modulo $P_0$\\
\midrule
$1,2,\ldots,16$ & $605109056$\\
$1,3,5,\ldots,29,33$ & $456026547$\\
\bottomrule
\end{tabular}
\end{center}
Both are nonzero. The first determinant gives existence and
uniqueness of $E$ over $\Q$. The odd coefficients of $B$ vanish, so
$A-B=-20\,643\,840q^{33}+O(q^{34})$. Using the second set of indices for the odd block
and $2,4,\ldots,32$ for the even block gives an invertible block
triangular matrix. The rank through $33$ is $32$, so the rank
through $32$ is exactly $31$. The row at $31$ is dependent on earlier rows since the nine
odd primes below $31$, together with the evaluation at $1$, determine
every polynomial of degree at most nine. Hence the ranks through
$30$ and $31$ are both $30$. In particular,
\begin{equation}\label{eq:33}
 B_{I_3}(2)=33.
\end{equation}

\subsection{A finite calculation with local rows}
For each $K\mid 75600$ and $u\in\U(c(K))$ scan \eqref{eq:rows} in
increasing order of $n$. Retain a row if it increases the rank over
$\mathbb F_{P_0}$ and stop at rank $t$. Denote the last retained index
by $h_J(K,u)$ for $I=I_J$. A full rank square matrix over this field
has nonzero integer determinant, which proves the required rank over
$\C$. Only upper bounds on the last indices are used.

There are $120$ choices of $K$ since $75600=2^4 3^3 5^2 7$.
Formula~\eqref{eq:dim} gives $R(75600)=432$ choices of $(K,u)$.
The table records the sum and maximum over these pairs.
\begin{center}
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$J$ & $t$ & $\sum h_J$ & $\max h_J$ & A maximizing $(K,u)$ &
Pairs with $h_J>tK$\\
\midrule
$2$ & $12$ & $132473$ & $1121$ & $(75600,41)$ & none\\
$3$ & $16$ & $200523$ & $1661$ & $(75600,41)$ & $(2,0)$ only\\
\bottomrule
\end{tabular}
\end{center}
In the last entry $h_3(2,0)=33$. Here is full pseudocode for the
calculation. Rows are indexed from $1$ to $t$ in their coordinates,
and reductions of vectors take place modulo $P_0$.

\begin{quote}
\small
\begin{verbatim}
for J in {2,3}:
  t = 4*(J+1)
  for n from 1 to 1661:
    for w in {0,2,4,6}:
      S[w] = sum(a^w for a from 1 to n if a divides n)
    V[n] = vector(n^j*S[w] for (w,j) in I_J in lexicographic order)
  for K in positive divisors of 75600:
    c = largest a with a^2 dividing K
    for u from 0 to c-1 with gcd(u,c) = 1:
      B = empty dictionary
      for n from 1 to 1661:
        if gcd(n,K) != 1 or n mod c != u: continue
        v = V[n] mod P_0
        for i from 1 to t:
          if v[i] = 0: continue
          if i in B:
            v = v - v[i]*B[i]
          else:
            B[i] = inverse(v[i])*v
            break
        if size(B) = t:
          record (J,K,u,n)
          break
      assert size(B) = t
\end{verbatim}
\end{quote}
Each stored row has first nonzero coordinate $i$ with value one.
The procedure thus tests independence by elimination. To reproduce
the two displayed determinants, use the indicated rows and multiply
the pivots before normalization, including the sign of the permutation
of pivot coordinates.

\begin{proof}[Proof of Theorem~\ref{th:family}]
For $K\mid M$ write $K=K_0Q'$ with $K_0\mid M_0$ and $Q'\mid Q$.
Since $Q'$ is squarefree and coprime to $K_0$, $c(K)=c(K_0)$.
All selected rows at $K_0$ have indices at most $1661$ and hence are
coprime to $Q'$. They remain admissible at $K$.

For $J=2$ these rows have $n\le12K_0\le12K$. For $J=3$ they have
$n\le16K$ except possibly for $K_0=2$, where $n\le33$. If $K_0=2$
and $Q'>1$, then $33\le16K$ as well. Restoring the dilation $d=M/K$
and using Lemma~\ref{lem:tri} gives the asserted upper bounds.
Lemma~\ref{lem:lower} supplies the bounds $12M$ and $16M$ from below.
For even $M$, \eqref{eq:33} and the substitution $q\mapsto q^{M/2}$
give the stronger lower bound $33M/2$.
\end{proof}

For example $R(144)=24$. At this level $I_2$ gives dimension $288$
and shortest prefix $1728$, while $I_3$ gives dimension $384$ and
shortest prefix $2376$. The restriction on $M$ in
Theorem~\ref{th:family} arises from reusing the same finite sets of
rows at every additional squarefree factor.

\section{Positive residues for even weights}\label{sec:residues}

Assume in this section that every weight in $I$ is even. We describe
a second matrix with the same rank at every truncation. We give the
normalization explicitly since the derivative order will appear as
a power of the pole location.

Write $\alpha=h/c$ in lowest terms and let $\bar h$ denote the
inverse of $h$ modulo $c$. Both phases $h/c$ and $-\bar h/c$ are
understood as zero for $c=1$. Put $q=\exp(-4\pi^2z)$ with $z>0$.
For $\operatorname{Re}s>w+1$ define
\begin{align}
 A_{w,\alpha}(s)
 &=\sum_{n\ge1}\sigma_w(n)\ee(\alpha n)n^{-s}\notag\\
 &=c^{w-2s}\sum_{u,v=1}^c\ee(huv/c)
                     \zeta(s-w,u/c)\zeta(s,v/c).\label{eq:A}
\end{align}
Here $\zeta(s,x)$ is the Hurwitz zeta function. The second line
follows by writing $n=ab$ and grouping $a,b$ modulo $c$. Mellin
inversion expresses $F_{w,d,\alpha}(q)$ as the integral of
\[
 \Gamma(s)(4\pi^2dz)^{-s} A_{w,\alpha}(s)
\]
on any such vertical line, oriented upwards and divided by $2\pi\ii$.
Write $L_{w,d,\alpha}(z)$ for the sum of the residues at the distinct
points in $\{0,1,w+1\}$, including a possible logarithmic term.
Shifting the line to $\operatorname{Re}s=-R-1/2$ for any positive
integer $R$ leaves a remainder $O_R(z^{R+1/2})$. Indeed the
Euler--Maclaurin formula gives polynomial growth for the finitely
many Hurwitz functions on fixed vertical strips away from their poles,
and Stirling's formula gives exponential decay for $\Gamma$.

Define the formal power series $G=G_{w,d,\alpha}$ by the resulting
asymptotic expansion
\[
 F_{w,d,\alpha}(\exp(-4\pi^2z))
 \sim L_{w,d,\alpha}(z)+C_w z^{-w}G(z),\qquad
 C_w=(-1)^{w/2+1}\frac{4}{(2\pi)^{w+2}},
\]
where $[z^m]G=0$ for $m\le w$. Its Borel transform is
$\widehat G(\xi)=\sum_{m\ge0}([z^m]G)\xi^m/m!$.

\begin{proposition}\label{prop:res}
The transform $\widehat G$ is meromorphic on $\C$ with simple poles
at $\lambda_\ell=\ell/(dc^2)$ for $\ell\in\Z\setminus\{0\}$ and
\begin{equation}\label{eq:res}
 \Res_{\xi=\lambda_\ell}\widehat G(\xi)=
 -\frac{\ee(-\bar h\ell/c)\sigma_w(|\ell|)}{2(dc)^{w+1}}.
\end{equation}
\end{proposition}
\begin{proof}
For $r\ge1$ put $m=w+r$. The residue at $s=-r$ gives
\[
 [z^m]G=\frac{(-1)^r(4\pi^2d)^r}{C_w r!}A_{w,\alpha}(-r).
\]
Use the absolutely convergent expansion for $0<x\le1$
\[
 \zeta(-r,x)=\frac{r!}{(2\pi\ii)^{r+1}}
     \sum_{a\ne0}\frac{\ee(ax)}{a^{r+1}},
\]
which follows from \cite[formulas 25.11.14 and 24.8.3]{DLMF}.
Apply it at both $-m$ and $-r$ in \eqref{eq:A}. Summation over $v$
first yields
\[
 \sum_{u,v=1}^c\ee((huv+au+bv)/c)=c\,\ee(-\bar h ab/c).
\]
For each signed product $\ell=ab$ the identity
$a^{-m-1}b^{-r-1}=b^w/\ell^{m+1}$ gives a numerator sum
$2\sigma_w(|\ell|)$ since $w$ is even. Simplifying the powers yields
\[
 \frac{[z^m]G}{m!}
  =\frac{c^{1-w}(dc^2)^m}{2d^w}
       \sum_{\ell\ne0}\frac{\ee(-\bar h\ell/c)\sigma_w(|\ell|)}
                               {\ell^{m+1}}.
\]
Summing from $m=w+1$ onwards gives
\[
 \widehat G(\xi)=
 \sum_{\ell\ne0}\frac{\ee(-\bar h\ell/c)\sigma_w(|\ell|)}
                         {2(dc)^{w+1}}
 \left(\frac1{\lambda_\ell-\xi}
       -\sum_{k=0}^{w}\frac{\xi^k}{\lambda_\ell^{k+1}}\right).
\]
This identity holds first for $|\xi|<1/(dc^2)$. On compact sets
away from the poles the tail is dominated by a constant times
$\sum_{\ell\ne0}\tau(|\ell|)/|\ell|^2=2\zeta(2)^2$. This proves
the continuation and \eqref{eq:res}.
\end{proof}

\begin{corollary}\label{cor:dual}
Index columns by all allowed $(w,j,d,h/c)$ at level $M$. For every
$N$, the matrix with rows $1\le n\le N$ and entries
\[
 \Res_{\xi=n/M}\bigl(\xi^j\widehat G_{w,d,h/c}(\xi)\bigr)
\]
has the same rank as the matrix with entries $[q^n]D^jF_{w,d,h/c}$.
Thus the shortest prefix attaining the full residue rank is $B_I(M)$.
\end{corollary}

\begin{proof}
Put $d'=M/(dc^2)$. A pole at $n/M$ occurs exactly when $d'\mid n$,
with $\ell=n/d'$. Formula~\eqref{eq:res} gives
\[
 \Res_{\xi=n/M}\bigl(\xi^j\widehat G_{w,d,h/c}(\xi)\bigr)
 =-\frac{M^{-j}}{2(dc)^{w+1}}\,[q^n]D^j F_{w,d',-\bar h/c}.
\]
The map $(d,h/c)\mapsto(d',-\bar h/c)$ preserves the level and
is an involution on its full set of pairs. The two matrices differ
by a column permutation and nonzero column factors.
\end{proof}

The factor $\xi^j$ in Corollary~\ref{cor:dual} specifies the precise
residue operation. The permutation acts on the full set of phases
before the elimination in Lemma~\ref{lem:elim}. The conclusion concerns
the rank of every prefix, including those at which the rows are still
dependent.

\section*{Computational supplement}
The script \texttt{anc/check\_33.py} computes $E$ over $\Q$, lists
the coefficients of $A$ and $B$ through $q^{33}$ and checks each
prefix rank. The script \texttt{anc/check.py} verifies the finite
calculations in Section~\ref{sec:examples}, including both sets of
$432$ local rank checks. Both scripts use the Python standard library.
Their outputs are in \texttt{anc/check\_33.txt} and \texttt{anc/check.txt}.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on coefficient tests for twisted divisor sums in the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, the construction and verification of examples, and the preparation of the English manuscript. This included the two series that first differ at the thirty-third coefficient, exact rational calculations at level two, and the finite rank checks used in Theorem 1.3. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}